\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,geometry}
\usepackage[hidelinks]{hyperref}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\ATC}{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-arithmetic-tensor-curve-December-30-2026/XXII/paper.tex}
\newcommand{\atc}[2]{\href{\ATC\#L#1-L#2}{#1--#2}}
\title{The Burger--Li--Sarnak Spectrum from Bounded Arthur Parameters: A Conditional Proof}
\author{Ma Yicen}
\date{January 1, 2027}
\begin{document}
\maketitle
\begin{abstract}
Assuming the bounded Arthur-parameter and discrete-spectrum support hypothesis H drawn from OpenAI's Arithmetic Tensor Curve, Paper XXII, we derive the predicted scalar Laplace spectral inclusion for finite-volume real hyperbolic congruence manifolds, including trialitarian lattices in dimension seven. An adjoint-root parity lemma uses the commuting Weil and Arthur circles and is independent of the global hypothesis. Combined with the original inclusion of Burger, Li and Sarnak, this gives equality of the closed spherical spectrum for the original quadratic-form congruence tower. We also give a conditional result for low coclosed-form eigenvalues on compact quotients. The global input and the full proof have not been independently verified; finite root calculations do not establish them.
\end{abstract}
\section{Statements}
Let $M=\Gamma\backslash\mathbb H^n$ be a finite-volume real hyperbolic congruence manifold of curvature $-1$, with $n\ge2$. Write $\Delta$ for the nonnegative scalar Laplacian and put $\rho=(n-1)/2$. We use $\rho^2$ as a threshold also for compact $M$.
\paragraph{Theorem A (Spectrum at a single level).} Under the discrete-spectrum hypothesis H in Section~\ref{sec:H},
\[
\Spec_{L^2}(\Delta_M)\subseteq
\{j(n-1-j):j\in\Z,\ 0\le j<\rho\}\cup[\rho^2,\infty).
\]
This includes trialitarian congruence lattices in dimension seven, central isogeny variants and noncompact finite-volume quotients.
\paragraph{Theorem B (Equality for the original congruence tower).}
Let $q$ be a quadratic form over a totally real field $k$, of signature $(n,1)$ at one real place and definite at all other real places. Set $G=\operatorname{Res}_{k/\Q}\SO(q)$. In the normalization of Burger, Li and Sarnak \cite[Example B]{BLS}, taking representatives modulo $s\sim-s$, H implies
\[
\widehat{G}_{\mathrm{Raman}}=i[0,\infty)\cup\{\rho-j:j\in\Z,\ 0\le j<\rho\}.
\]
The left side is obtained by taking the closure of the spherical spectra over all congruence levels. Inclusion from right to left is (4) in the original paper. Theorem A supplies the opposite inclusion. The values in the table need not all occur on any one quotient.
\begin{center}
\begin{tabular}{ccc}\toprule
Dimension & Threshold $\rho^2$ & Allowed values below it\\\midrule
3&1&0\\
4&$9/4$&0, 2\\
5&4&0, 3\\
7&9&0, 5, 8\\
8&$49/4$&0, 6, 10, 12\\\bottomrule
\end{tabular}
\end{center}
\paragraph{The local obstruction.}
Combine the Weil and Arthur circles in the adjoint representation. Every odd weight space acquires a nondegenerate alternating pairing. For $n\ge4$ an off-lattice parameter would force either a nonintegral circle weight or a one-dimensional odd weight space. The argument is invariant under diagram automorphisms, so triality presents no lifting problem.

The local lemma and the reduction are proved here. The multiplicity and packet results of the arithmetic tensor curve preprint are external inputs. See Section~\ref{sec:scope} for scope and prior work.
\section{The precise input from the arithmetic tensor curve}\label{sec:H}
\paragraph{Hypothesis H (Archimedean support of the discrete spectrum).}
Take the semisimple group $G$ of Section~\ref{sec:discrete} and an irreducible discrete automorphic constituent $\pi$.
Assume there is a global bounded Arthur parameter whose ordinary part induces the full Galois permutation image on the absolute simple factors of the dual group $D$. At the real place it gives
\[
\psi: W_{\R}\times\SL_2(\C)\longrightarrow {}^LG_{\R},\qquad
\psi(w,g)=r(w)J(g).
\]
Here $r$ has relatively compact image in the coordinates consisting of $D$ and the finite Galois action. The global algebraic Arthur homomorphism $J$ commutes with the entire ordinary part. Write $W_{\R}=\C^\times\cup\mathbf j\C^\times$ with $\mathbf j^2=-1$ and $\mathbf j z\mathbf j^{-1}=\overline z$. We need two assertions.

\paragraph{H1.} The real representation has the infinitesimal character of the evaluation of $\psi$. Suppressing the Weil projection, for $z\in\C^\times$ write
\[
\varphi_\psi(z)=\psi(z,\diag(|z|,|z|^{-1}))=z^a\overline z^b.
\]
Its infinitesimal character is the conjugacy class of $a$. The Weil norm is $|z|^2$.
\paragraph{H2.} If $J$ is trivial, the real representation is tempered. This is used only in low dimension.
\subsection*{How Paper XXII gives H}
The links identify the exact lines of the 30 December 2026 source. We use the full real group before restricting the adjoint action to the summand of interest.
\begin{center}
\begin{tabular}{p{.23\linewidth}p{.69\linewidth}}\toprule
Lines in XXII & Input used\\\midrule
\atc{3623}{3651}& Choose coherent markings via global rigidification. The outer action belongs to the quasi-split inner form's $L$-group.\\[3pt]
\atc{518}{550}, \atc{568}{600}& Boundedness survives localization. Evaluation inserts the positive norm diagonal. See also X, Lemma 2.1 for the Weil quotient.\\[3pt]
\atc{809}{814}, \atc{121660}{121688}& Positive discrete multiplicity requires a bounded elliptic index with all local enhancement spaces nonzero.\\[3pt]
\atc{1007}{1027}, \atc{12815}{12824}& Coefficients vanish outside the infinitesimal space. The real orbit comparison fixes the conjugacy class of $a$, giving H1.\\[3pt]
\atc{4233}{4255}& For trivial $J$, only ordinary labels at the bounded parameter occur. The real local correspondence gives H2.\\\bottomrule
\end{tabular}
\end{center}
Indeed, if every index lacked even one local member, every summand in the multiplicity formula would vanish. No assertion that a functorial transfer stays discrete is required. Members of an Arthur packet can have different ordinary parameters.
See Kaletha \cite[Lemma 3.6.1]{K}, Adams--Barbasch--Vogan \cite[(22.8)]{ABV} and Adams--Vogan \cite[proof of Theorem 1.5]{AV}.
\section{Parity for a bounded real Arthur parameter}
Let $V$ be the semisimple dual Lie algebra, or any semisimple direct summand stable under the real $L$-group. Its Killing form $B$ is complex bilinear, symmetric and nondegenerate. All Lie algebra automorphisms preserve it, including the diagram automorphisms. Write $R=\Ad\circ\psi$ for the joint action on $V$, including the Weil action on the based root datum.
\paragraph{Lemma 1.}
For a bounded real Arthur parameter, the real parts of the eigenvalues of $\ad(a)$ lie in $\tfrac12\Z$. For every $c\in\tfrac12\Z\setminus\Z$, the total multiplicity of eigenvalues with real part $c$ is even. In particular, when the spectrum is real, every simple eigenvalue is an integer.
\begin{proof}[Proof. Two commuting circles]
Write $z=e^{t+i\theta}$. Boundedness makes the action of $\C^\times$ in the first factor a direct sum of unitary characters. It commutes with the algebraic diagonal torus of the second factor. On a simultaneous weight space the action is
\[
R(z,\diag(x,x^{-1}))\mapsto e^{i\beta t+ik\theta}x^m,
\qquad\beta\in\R,\quad k,m\in\Z.
\]
Evaluate at $x=|z|=e^t$ and compare the character with $z^u\overline z^v$. This yields
\[
u-v=k,\qquad u+v=m+i\beta,\qquad 2u=k+m+i\beta.
\]
Thus the eigenvalue $u$ of $\ad(a)$ has real part $(k+m)/2$. Now put
\[
U(\theta)=R(e^{i\theta},\diag(e^{i\theta},e^{-i\theta})),\qquad
S=R\!\left(\mathbf j,\begin{pmatrix}0&1\\-1&0\end{pmatrix}\right).
\]
Let $V_d$ be the space where $U(\theta)$ acts by $e^{id\theta}$. It is the sum of the simultaneous weight spaces with $k+m=d$. The two entries defining $S$ invert their respective circles and square to $-1$ and $-I$. Consequently
\[
SU(\theta)S^{-1}=U(-\theta),\qquad S^2=U(\pi),\qquad SV_d=V_{-d}.
\]
By invariance, $B$ pairs two weight spaces trivially unless the weights sum to zero. Nondegeneracy therefore gives a perfect pairing of $V_d$ with $V_{-d}$. On $V_d$ the form
\[
C_d(v,w)=B(v,Sw)
\]
is nondegenerate. Symmetry and invariance of $B$ give
\[
C_d(w,v)=B(Sv,w)=B(v,S^{-1}w)=(-1)^d C_d(v,w).
\]
For odd $d$ this is an alternating form, so $\dim V_d$ is even. This proves the lemma.
\end{proof}
This argument is independent of H. In particular it does not lift a projective parameter to a vector representation or choose a central sign for such a lift.
\section{A multiplicity-one eigenvalue forces quantization}
\subsection*{The spherical parameter and the dual roots}
The real rank-one spherical classification and the Casimir formula give, for $\lambda<\rho^2$,
\[
\lambda=\rho^2-s^2,\quad 0<s\le\rho,\quad
\nu=(s,b_1,\ldots,b_{\ell-1}),\quad \ell=\left\lfloor\frac{n+1}{2}\right\rfloor.
\]
Here $\nu$ is a representative of the infinitesimal character. The tail $b_i=\rho-i$ is that of the trivial representation of the compact Levi part, locally $\SO(n-1)$, hence its half-sum of positive roots. The half-sum for the full group is $(\rho,b_1,\ldots,b_{\ell-1})$. The difference of squared norms gives $\lambda$ in curvature $-1$. At $s=\rho$ take the trivial quotient. See Bergeron--Clozel \cite[Sections 6.3--6.4]{BC1}.
\begin{center}
\begin{tabular}{ccc}\toprule
Dimension & Tail & Dual roots ($i<j$)\\\midrule
$n=2\ell-1$&$\ell-2,\ell-3,\ldots,0$&$D_\ell:\ \pm e_i\pm e_j$\\
$n=2\ell$&$\ell-3/2,\ell-5/2,\ldots,1/2$&$C_\ell:\ \pm e_i\pm e_j,\ \pm2e_i$\\\bottomrule
\end{tabular}
\end{center}
Here $e_i$ denotes a coordinate functional. In even dimension the original root system is $B_\ell$ and the dual is $C_\ell$. For $n=2$ the tail is empty. By H1 the eigenvalues of $\ad(a)$ on the summand attached to the noncompact real group are the root values on $\nu$, each root counted once, together with zeros from the Cartan. A different identification by a diagram automorphism merely permutes the roots.
\paragraph{Lemma 2.} For $n\ge4$ one has $s\in\rho+\Z$.
\begin{proof}
Otherwise put $b=b_1=\rho-1>0$. The value $u=s+b$ of the root $e_1+e_2$ is nonintegral since $\rho+b=n-2$ is integral. We claim it occurs just once.

\emph{Roots avoiding the first coordinate} give integers. The tail coordinates are either all integers or all in $\tfrac12+\Z$.

\emph{Mixed roots} give $\pm s\pm b_j$. Their unique largest value is $s+b$, since $s$ is positive and $b$ is the unique largest positive tail entry.

\emph{The additional roots} in type $C_\ell$ give $\pm2s$ if they involve the first coordinate. Equality to $u$ would give $s=b$, contrary to the assumption.

This simple noninteger eigenvalue contradicts Lemma 1.
\end{proof}
\subsection*{Dimensions two and three}
A spherical representation with $s>0$ is nontempered. H2 and the projection argument in Section~\ref{sec:discrete} imply that $E=dJ\!\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)$ has nonzero projection to the active summand. There $[a,E]=E$, since $r$ commutes with $J$ and the raising operator has weight two. The only positive root value in $C_1$ is $2s$, forcing $s=1/2$. In $D_2$ both positive values are $s$, forcing $s=1$. Both give $\lambda=0$. Parity alone would allow $s=1/2$ in dimension three.
\section{From a small eigenvalue to a discrete constituent}\label{sec:discrete}
\subsection*{Congruence covers and strong approximation}
Start with the defining semisimple arithmetic model, restricting scalars to $\Q$ if necessary. In its simply connected cover take the $\Q$-simple factor $G$ containing the noncompact real factor. Separate factors compact at infinity may be discarded. The action on $\mathbb H^n$ has compact kernel. Choose a sufficiently small compact open $K_f\subset G(\A_f)$ mapping into the prescribed level. The image $\Gamma'$ of $G(\Q)\cap(G(\R)\times K_f)$ in the isometry group is an arithmetic lattice contained in $\Gamma$, hence of finite index. We only pull functions up to this cover. The image of a spin level need not be assumed to be an adjoint congruence level.

Let $K_\infty$ be a maximal compact subgroup including the remaining compact real factors, and set $U=K_\infty K_f$. Strong approximation applies since $G$ is simply connected, $\Q$-simple and noncompact at infinity. By Arthur \cite[Theorem 2.1(a)]{A},
\[
\Gamma'\backslash\mathbb H^n\cong G(\Q)\backslash G(\A)/U.
\]
\subsection*{Finite multiplicity below the threshold}
For a compact quotient this follows by ellipticity. Each cusp has metric $dt^2+e^{-2t}g_N$ with $N$ compact and flat. Writing a function supported in the cusp interior as $f=e^{\rho t}u$, integration by parts for compact support gives
\[
\int |\partial_t f|^2e^{-2\rho t}\,dt\,dN
=\int (|\partial_tu|^2+\rho^2|u|^2)\,dt\,dN\ge\rho^2\|f\|^2.
\]
Density gives the bound on the Dirichlet form domain. If a spectral subspace for $[0,c]$ with $c<\rho^2$ were infinite dimensional, take an orthonormal sequence in it. Energy is at most $c$, and local Rellich compactness forces the mass in every fixed compact set to tend to zero. Localize with smooth core and cusp cutoffs whose squares sum to one. The energy error, the mass weighted by the sum of squared cutoff gradients, tends to zero. The cusp mass tends to one, contradicting the bound. This applies to both the original level and the cover.
\subsection*{Extracting an irreducible summand}
Let $W$ be the closed span of all adelic right translates of the pulled-back $U$-fixed eigenfunction. The normalized Casimir of the noncompact factor induces the scalar Laplacian on spherical vectors. Its eigenvalue equation holds throughout $W$ distributionally by centrality and continuity into distributions. Thus $0<\dim W^U<\infty$ by the preceding paragraph and elliptic regularity. The commutant injects into $\operatorname{End}(W^U)$ by restriction since $W^U$ contains a cyclic vector. A minimal nonzero projection in this finite-dimensional star algebra cuts out an irreducible summand and does not kill the cyclic vector. Indeed a proper nonzero closed invariant subspace of its range would give a strictly smaller projection in the commutant. This yields a discrete automorphic $\pi$, spherical almost everywhere. Residual representations are included.
\subsection*{Projection in low dimension}
H2 forces $J$ to be nontrivial since the real representation is nontempered. The set of absolute simple factors with nonzero projection of $dJ$ is stable under the ordinary part by commutation. By H its permutation image is the full Galois image, which is transitive by $\Q$-simplicity. Every projection is therefore nonzero, including both factors of $D_2$ in dimension three.
\section{Conclusion and the trialitarian case}
\subsection*{Proof of Theorems A and B}
For $\lambda<\rho^2$ apply Section~\ref{sec:discrete}, H and the local argument. Then $s\in\rho+\Z$ and $0<s\le\rho$. The integer $j=\rho-s$ satisfies $0\le j<\rho$ and
\[
\lambda=\rho^2-(\rho-j)^2=j(n-1-j).
\]
This proves A. For the quadratic-form tower in B the spherical topology is the parameter topology modulo sign. By A every congruence level has parameters in the closed set on the right of B. Deep torsion-free principal levels suffice by pullback. Passing to the union and its closure preserves the inclusion. Equation (4) of BLS \cite{BLS} gives the reverse inclusion, proving B. Each allowed isolated point is realized somewhere in that tower.
\subsection*{Why triality causes no exception}
In dimension seven $\rho=3$ and the infinitesimal character is $(s,2,1,0)$. In the 28-dimensional adjoint representation of $D_4$ the 24 root lines and four-dimensional Cartan give the following multiset. Signs are independent and $\times2$ means repetition.
\begin{center}
\begin{tabular}{lcc}\toprule
Source & Values with multiplicity & Dim.\\\midrule
First coordinate & $\pm s\pm2,\ \pm s\pm1,\ (\pm s)\times2$ & 12\\
Tail only & $\pm2\pm1,\ (\pm2)\times2,\ (\pm1)\times2$ & 12\\
Cartan & $0$ four times & 4\\\bottomrule
\end{tabular}
\end{center}
For nonintegral $s$, the value $s+2$ is simple and nonintegral. The adjoint representation and the Killing form survive even when the global outer action permutes the three eight-dimensional representations. Lemma 1 rules out this value, giving
\[
s\in\{1,2,3\}\quad\Longrightarrow\quad
\Spec(\Delta_M)\cap[0,9)\subseteq\{0,5,8\}.
\]
\paragraph{Corollary (Coclosed forms on compact quotients).}
Suppose $M$ is compact, $n\ge4$ and $0\le k<\rho$. Under H the allowed eigenvalues on coclosed $k$-forms below $(\rho-k)^2$ are
\[
(\rho-k)^2-(\rho-j)^2,\qquad j\in\Z,\quad k\le j<\rho.
\]
Pullback preserves coclosedness. In the exterior $k$-th cotangent type, the positive coclosed branch has $\lambda=(\rho-k)^2-s^2$ by the Matsushima formula and Bergeron--Clozel \cite[Section 6.3]{BC2}. Its compact Levi tail is obtained by removing $\rho-k$ from $\rho,\rho-1,\ldots$ down to $0$ or $1/2$. It retains a unique largest positive entry and the same residue class modulo one. Compactness gives discrete spectrum with finite multiplicity at this fixed type. Thus Lemma 2 applies with the new maximum in place of $\rho-1$. Zero is already listed. In dimension seven, the lists for degrees 1 and 2 are respectively $\{0,3\}$ below 4 and $\{0\}$ below 1.
\section{Scope, prior work and checks}\label{sec:scope}
\subsection*{What the argument adds}
BLS formulated the tower equality. BC1 already treated the implication from Arthur's conjectures in the special orthogonal setting. BC2, Theorem 1.2, provides an approximation in the nontrialitarian case. BC3 concerns the cohomology of trialitarian seven-manifolds. The argument here uses a simple eigenvalue in the dual Lie algebra, which treats central quotients and triality uniformly. No priority claim is made.
\paragraph{Conditional status.}
We have checked how the formulation of ATC XXII gives H. This note does not independently establish the underlying constructions, local packets or multiplicity formula. Given H, the proof requires no separate Riemann hypothesis, BSD or Ramanujan conjecture for $GL_n$.
\paragraph{Checks and provenance.}
The accompanying program checks a grid of denominator 12 in dimensions 2 through 32. Of 17,136 test points, 15,624 trigger the simple-root-value test of Lemma 2. In dimension three, $s=1/2$ passes parity but fails the raising-operator test. These finite checks concern only the root calculations. This is an AI-assisted research draft, retypeset from the English version archived at \href{https://doi.org/10.5281/zenodo.25859307}{doi:10.5281/zenodo.25859307}. The paper and upstream ATC inputs have not been independently verified; no peer review or Lean formalization is claimed.

\end{document}